\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.925in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Homotopy descent through shifted Banach completions for curved modules},
  pdfauthor={Qingyun Zeng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\calL}{\mathcal L}
\newcommand{\ct}{\widehat\otimes_\pi}
\newcommand{\liminv}{\varprojlim}
\newcommand{\gr}{\#}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\E}{\mathbb E}
\newcommand{\sS}{\mathsf S}
\newcommand{\sT}{\mathsf T}
\newcommand{\sd}{\mathsf d}
\newcommand{\sK}{\mathsf K}
\newcommand{\st}{\mathsf t}

\title[Homotopy descent for curved modules]
{Homotopy descent through shifted Banach completions\\
for curved modules}
\author{Qingyun Zeng}
\date{December 21, 2026. Revised December 22, 2026}

\begin{document}
\begin{abstract}
Let \(A\) be a curved differential graded Fr\'echet algebra concentrated
in degrees \(0,\ldots,N\). Assume that its regularizing parametrix,
smoothing operators and multiplication bounds have a common base \(b\).
For every \(j\geq b+N\), base change to the shifted Banach completion
\(A_j\) induces a continuous chain homotopy equivalence on Hom complexes.
This holds for cohesive modules and for graded-free modules on Banach
fibers supported in finitely many degrees. We construct both homotopies
on an inverse system of bounded operator spaces, allowing noninjective
transitions. Thus a homotopy equivalence given over \(A_j\) descends
over \(A\). This proves the final descent step in Antweiler and Block's
perfectness argument once the cohesive model and the completed
equivalence are given. A finite-jet example shows that even finite-rank
transitions can fail to admit a compatible smoothing family.
\end{abstract}
\maketitle

\section{Introduction}

The proof of Antweiler and Block's perfectness criterion ends with a
descent problem \cite[Proposition~2.5.2, pp.~18--19]{AB}. Let \(P\)
be a curved module with underlying graded module \(A^\gr\ct B\), where
\(B\) is a graded Banach space, and let \(R\) be a cohesive module.
For a shifted Banach completion \(A_j\), when does
\[
 P_j\simeq R_j \quad\text{over } A_j
 \qquad\Longrightarrow\qquad
 P\simeq R \quad\text{over } A
\]
hold for continuous homotopy equivalences?

Antweiler and Block state a Hom comparison for cohesive modules and
extend the assertion of quasi-full faithfulness to graded-free modules
on Banach spaces \cite[Theorem~2.4.1 and Remark~2.4.3]{AB}.
The final step on p.~19 identifies the seminorm completion of smooth
Hom with Hom after base change. In the natural operator norm, density
can fail for infinite-dimensional \(B\). For example, continuous
linear maps from \(H^j(S^1)\) into \(C^\infty(S^1)\) induce compact
operators on \(H^j(S^1)\). Their norm closure misses the identity
(Section~\ref{sec:obstruction}).

We identify a smooth morphism with its compatible family of bounded
realizations at all levels. We adapt the bootstrap and form-degree
arguments of \cite[Lemma~2.1.7 and Proposition~2.2.6]{AB} to this
inverse system. A correction makes the lifts into chain maps even
when the transitions have kernels. One summable choice of smoothing
errors controls the homotopies at level \(j\) and on the entire inverse
limit. A strict graded-free enlargement extends the comparison to
cohesive summands.

The fibers may be infinite-dimensional in each of finitely many
degrees. The threshold for \(j\) depends only on the coefficient data,
so one can fix \(j\) before choosing \(R\).
Section~\ref{sec:application} spells out which inputs the descent
step requires.

\section{Hypotheses and main results}
\label{sec:setup}

\subsection{Curved left modules}

We work over \(\C\) with continuous maps and completed projective
tensor products. We write \(\calL(E,F)\) for continuous linear maps,
with the operator norm when \(E,F\) are Banach. Let \(A=(A^\gr,d_A,c)\)
be a unital curved differential graded (cdg) algebra. Here \(A^\gr\)
denotes the underlying graded algebra and \(d_A\) is a derivation of
degree one with
\[
 d_A^2(a)=ca-ac,\qquad d_Ac=0,\qquad |c|=2.
\]
We use the left-module convention
\[
 d_M(am)=d_A(a)m+(-1)^{|a|}a\,d_Mm,\qquad d_M^2m=cm.
\]
A degree-\(n\) graded \(A\)-linear map \(u:M\to Q\) satisfies
\(u(am)=(-1)^{n|a|}a\,u(m)\). Its Hom differential is
\begin{equation}\label{eq:hom-differential}
 Du=d_Q u-(-1)^n u d_M.
\end{equation}
Since \(c\) has even degree, graded linearity gives
\(D^2u=cu-u(c\,\cdot)=0\) even when \(d_A^2\ne0\).

\subsection{Regularizing coefficient data}

Each \(A^q\) is a Fr\'echet space with increasing defining seminorms
\(\norm{\cdot}_{r,q}\), indexed by \(r\in\N_0\).
Write \(A^q_r\) for the Banach completion of the corresponding seminorm
quotient and \(p^q_{v,u}:A^q_v\to A^q_u\), \(v\geq u\), for its
contractive transitions. They need not be injective.

\begin{assumption}\label{ass:coefficients}
There are integers \(N,b\geq0\) such that \(A^q=0\) for \(q\notin[0,N]\)
and the following data have common coefficient base \(b\).
\begin{enumerate}
\item There are continuous coefficient operators \(S_A,T_A,K_A\), of
cochain degrees \(-1,0,0\), respectively, with \(T_A\) invertible and
\begin{equation}\label{eq:coefficient-parametrix}
 d_A S_A+S_A d_A=T_A-K_A.
\end{equation}
For every \(r\geq b\), the maps
\[
 \begin{gathered}
 S_A:A^q_r\longrightarrow A^{q-1}_{r+1},\qquad
 K_A:A^q_r\longrightarrow A^q_{r+1},\\
 T_A^{\pm1}:A^q_r\longrightarrow A^q_r
 \end{gathered}
\]
are bounded. The maps \(d_A:A^q_r\to A^{q+1}_{r-1}\) are bounded
for \(r\geq b+1\). All these extensions commute with the transitions.
\item For \(r\geq b\), multiplication satisfies
\begin{equation}\label{eq:multiplication}
 \norm{aa'}_{r,p+q}\leq m_{r,p,q}
             \norm{a}_{r,p}\norm{a'}_{r,q},
 \qquad a\in A^p,\ a'\in A^q.
\end{equation}
Only products with \(p+q\leq N\) need be considered.
\item For each \(q\), smoothing operators induce bounded, compatible maps
\(t^{q,\epsilon}_r:A^q_r\to A^q_{r+1}\) for \(r\geq b\) and
\(\epsilon>0\). For \(r\geq b+1\) we require
\begin{equation}\label{eq:smoothing}
 \norm{p^q_{r+1,r-1}t^{q,\epsilon}_r-p^q_{r,r-1}}
                _{\calL(A^q_r,A^q_{r-1})}
       \longrightarrow0\quad(\epsilon\longrightarrow0).
\end{equation}
\end{enumerate}
Smoothing need not commute with \(d_A\) or multiplication.
\end{assumption}

These are the estimates we use from the Fr\'echet--Fredholm setup of
\cite[Definitions~2.1.1, 2.1.2 and~2.1.10]{AB}. Taking the maximum of
the finitely many bases for the coefficient degrees and products gives
a common \(b\). We require smoothing explicitly
(Section~\ref{sec:smoothing-obstruction}) and allow arbitrary Banach
fibers in each degree.

Put
\begin{equation}\label{eq:threshold}
 J=b+N,\qquad (A_\ell)^q=A^q_{\ell-q}\quad(\ell\geq J).
\end{equation}
For \(p+q\leq N\), both factors of a product project contractively to
index \(\ell-p-q\geq b\). A nonzero differential from degree \(q\)
starts at \(\ell-q\geq b+1\). Thus multiplication and the differential
are bounded on \(A_\ell\). Density in the coefficient completions
extends the algebra and curvature identities, giving Banach
cdg-algebras \(A_\ell\) and continuous cdg maps \(A\to A_\ell\).

\subsection{Modules and Hom topologies}

\begin{definition}\label{def:module-class}
A \emph{bounded Banach-fiber module} is a curved left \(A\)-module
whose underlying graded module is
\[
 P^\gr=A^\gr\ct B,
\]
where \(B=\bigoplus_a B^a\) has finite graded support and every \(B^a\)
is Banach. Its connection is specified on generators by continuous maps
\begin{equation}\label{eq:generator-maps}
 \E_P^k:B^a\longrightarrow A^k\ct B^{a+1-k},
 \qquad 0\leq k\leq N,
\end{equation}
so \(d_P=d_A\ct1+\widehat{\E_P}\).
The hat denotes graded \(A^\gr\)-linear extension of the degree-one
generator map. The connection is required to have curvature \(c\).

A \emph{cohesive module} is a curved left \(A\)-module \(R\) whose
underlying graded module is a continuous graded direct summand of
\(A^\gr\otimes W\) for some finite-dimensional graded \(W\).
\end{definition}

For either type put \(M_\ell=A_\ell\widehat\otimes_A M\), with the
completed balanced tensor product and the induced connection
\[
 d(\alpha\otimes_A m)=d_{A_\ell}\alpha\otimes_A m+
                     (-1)^{|\alpha|}\alpha\otimes_A d_Mm.
\]
The Leibniz rule makes this formula balanced. Writing \(a_\ell\) for
the image of \(a\) in \(A_\ell\), we have mutually inverse maps for
graded-free modules
\begin{equation}\label{eq:free-base-change}
 \begin{split}
 \alpha\otimes_A(a\otimes v)&\longmapsto
           \alpha a_\ell\otimes v,\\
 \alpha\otimes v&\longmapsto
           \alpha\otimes_A(1\otimes v).
 \end{split}
\end{equation}
Multiplication and insertion of the unit are continuous on completed
projective tensors. Balancing gives the inverse identities on
elementary tensors, hence everywhere. Thus
\(P_\ell^\gr=A_\ell^\gr\ct B\). The generator maps project to bounded
maps at each level, and the curvature identity extends by density.

For graded-free \(P,Q\) with fibers \(B,C\), respectively, we call
\(\Hom_A^n(P,Q)\) the \emph{smooth Hom} space in degree \(n\).
We give it the operator seminorms of the generator blocks
\[
 B^a\longrightarrow A^q_{\ell-q}\ct C^{a+n-q}
 \qquad(\ell\geq J).
\]
For cohesive summands we use the induced corner topologies
(Section~\ref{sec:projective}). The finite matrices relating any two
split presentations are bounded at each shifted level, so the
topology is independent of the presentation.

\begin{theorem}[Hom comparison]\label{thm:main}
Under Assumption~\ref{ass:coefficients}, let \(P,Q\) each be a bounded
Banach-fiber module or a cohesive module. For every \(j\geq J\), the
natural comparison
\begin{equation}\label{eq:main-comparison}
 \pi_j:\Hom_A^*(P,Q)\longrightarrow
                 \Hom_{A_j}^*(P_j,Q_j)
\end{equation}
is a continuous chain homotopy equivalence of complexes of vector
spaces, for the operator topologies just specified. In particular,
there are continuous operators \(F,H_j,H_\infty\), of degrees
\(0,-1,-1\), satisfying
\[
 1-\pi_jF=D_jH_j+H_jD_j,\qquad
 1-F\pi_j=DH_\infty+H_\infty D.
\]
The threshold \(J\) depends only on the chosen coefficient data of \(A\).
\end{theorem}

\begin{corollary}[Same-level descent]\label{cor:descent}
For two modules of the preceding class, a continuous homotopy equivalence
\(P_j\simeq R_j\) supplied at a fixed \(j\geq J\) descends to a continuous
\(A\)-linear homotopy equivalence \(P\simeq R\).
The descended maps represent the supplied homotopy classes at \(j\).
\end{corollary}

Sections~\ref{sec:actual}--\ref{sec:projective} prove the theorem.
The comparison \(\pi_j\) preserves identities and composition by
base change. Section~\ref{sec:descent} uses this property to descend
the equivalence with any choice of homotopy inverses \(F\).

\medskip
\noindent\textbf{Formalization.}
The Lean proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:descent}
construct the continuous maps \(F,H_j,H_\infty\) and recover both homotopy
classes at the prescribed level \(j\). The sources and build instructions
for Lean and Mathlib~4.37.1 are available on
\href{https://github.com/andyzengmath/math-research-lean-formalization/tree/1fb3ae96308465f88fb4db8def95379d0a244e3a/hom-descent-paper}{GitHub (revision~\texttt{1fb3ae9})}.

\section{Hom as an inverse limit}
\label{sec:actual}

Let \(P\) and \(Q\) be graded-free with fibers \(B\) and \(C\). Put
\begin{equation}\label{eq:actual-blocks}
 X_\ell^n=
 \bigoplus_{a,q}
 \calL\bigl(B^a,A^q_{\ell-q}\ct C^{a+n-q}\bigr).
\end{equation}
Only finitely many triples \((a,q,n)\) contribute. Give \(X_\ell\) the sum
of the block operator norms.

Restriction to \(1\otimes B\) identifies
\begin{equation}\label{eq:actual-hom}
 X_\ell^*=\Hom_{A_\ell}^*(P_\ell,Q_\ell).
\end{equation}
The inverse sends a generator map \(u\) of degree \(n\) to
\(\widehat u(a\otimes v)=(-1)^{n|a|}a\,u(v)\).
The product estimate at the output index gives continuity on projective
tensors. Conversely, restriction to each block is bounded by composing
with \(v\mapsto1\otimes v\) and a coordinate projection. The same
argument applies seminorm by seminorm over \(A\).

Let \(\rho_{v,u}:X_v\to X_u\), \(v\geq u\geq J\), be
postcomposition with the coefficient transitions, and put
\(\rho_\ell=\rho_{\ell+1,\ell}\).
These contractions commute with the Hom differentials.
They can have nonzero kernels (Example~\ref{ex:kernel}) or fail to have
dense range (Example~\ref{ex:circle}).

\begin{lemma}\label{lem:tensor-limit}
Let \(E\) be a Fr\'echet space with increasing defining seminorms and
\(E_r\) its Banach seminorm completions. For a Banach space \(C\),
\[
 E\ct C\cong\liminv_r(E_r\ct C)
\]
topologically. For a Banach space \(B\) and an inverse limit
\(Y=\liminv_r Y_r\) of Banach spaces, continuous linear maps
\(B\to Y\) with the coordinate operator seminorms identify with
\(\liminv_r\calL(B,Y_r)\).
\end{lemma}

\begin{proof}
Write \(Z_r\) for the completion of \(E\otimes C\) in the \(r\)-th
projective seminorm. Projection gives a contraction \(Z_r\to E_r\ct C\).
Conversely, the elementary tensor map into \(Z_r\) descends to
\((E/\ker\norm{\cdot}_r)\times C\) with product bound one.
Its bounded bilinear extension to \(E_r\times C\) induces the reverse
contraction. The maps are inverse on dense elementary tensors.

For a compatible tuple \(x_r\in E_r\ct C\), choose algebraic tensors
\(v_r\in E\otimes C\) whose \(r\)-th coordinates differ from \(x_r\)
by at most \(2^{-r}\). At any fixed \(s\leq r\), contractivity bounds
the corresponding error by \(2^{-r}\) as well. Thus \(v_r\) is Cauchy
for every projective seminorm and its limit has the desired
coordinates. The coordinate seminorms also give injectivity and the
claimed topology. The argument works on any cofinal tail.

A compatible family of bounded maps \(B\to Y_r\) defines a map
\(B\to Y\) pointwise. Continuity follows coordinatewise, and each
operator seminorm equals the norm of the corresponding map to \(Y_r\).
Conversely, projection recovers this family.
\end{proof}

Applying the lemma to the finitely many blocks, with the cofinal
indices \(\ell-q\), gives
\begin{equation}\label{eq:smooth-limit}
 X_\infty:=\liminv_{\ell\geq J}X_\ell
       \cong\Hom_A^*(P,Q).
\end{equation}
The generator formulas make \eqref{eq:smooth-limit} a chain map.
Smooth Hom need not be dense in \(X_j\).

\begin{example}[A Hom transition with nonzero kernel]\label{ex:kernel}
Let \(E\) be the space of rapidly decreasing sequences indexed by \(n\geq1\). Put
\[
 w_r(x)=\sum_{n\geq1}n^{2r}|x_n|,\qquad
 p_r(x)=w_r(x)+\mathbf1_{\{r\geq2\}}\Big|\sum_{n\geq1}n^5x_n\Big|.
\]
The increasing norms \(p_r\) define the usual topology since
\(w_r\leq p_r\leq w_r+w_3\). Write \(E_r\) for the \(p_r\)-completion.
The scaled coordinate vectors \(u_m=m^{-5}e_m\) have fifth moment one
and \(w_2(u_m)=1/m\).
Thus \((u_m)\) is \(p_2\)-Cauchy with limiting norm one and tends to
zero in \(E_1\). Its limit in \(E_2\) lies in \(\ker(E_2\to E_1)\).

Take \(A^0=\C\oplus E\), \(A^1=E\), zero elsewhere, with norms
\(|\lambda|+p_r(x)\) and \(p_{r+1}(y)\), respectively. The two copies of
\(E\) form a square-zero ideal and \(\C\) acts by scalars. Set \(c=0\),
\(T_A=1\), and
\[
 d_A(\lambda,x)=x,\qquad S_Ay=(0,y),\qquad K_A(\lambda,x)=(\lambda,0),
\]
with the remaining components zero. The product bound has constant one
and \(d_A\) is a derivation. The shift makes \(d_A:A_r^0\to A_{r-1}^1\)
for \(r\geq1\) and \(S_A:A_r^1\to A_{r+1}^0\) contractions.
The projection \(K_A\) gains any number of levels and
\(d_AS_A+S_Ad_A=1-K_A\).

Truncation \(P_m\) to the first \(m\) coordinates gives compatible
bounded maps \(E_r\to E_{r+1}\). For \(r\geq1\),
\[
 p_{r-1}((1-P_m)x)\leq \frac{2}{m+1}p_r(x).
\]
Indeed the moment occurs on the left only for \(r\geq3\), when
\(n^5\leq n^{2r}/(m+1)\) for \(n>m\). Thus \(P_m\) on both copies
and the identity on scalars give \eqref{eq:smoothing} as
\(m=\lceil1/\epsilon\rceil\to\infty\). This verifies
Assumption~\ref{ass:coefficients} with \(b=0,N=1\).
For \(P=Q=A\), evaluation at the unit identifies \(X_\ell^0\) with
\(\C\oplus E_\ell\), so \(\rho_{2,1}\) has the exhibited kernel.
\end{example}

\section{Smoothing an inverse system}
\label{sec:tower}

For a homogeneous operator \(V\) between cochain complexes, write
\[
 \partial V=D_{\mathrm{out}}V-(-1)^{|V|}VD_{\mathrm{in}}.
\]
Then \(\partial^2=0\) and the graded product rule holds.
In an inverse system \((X_\ell,\rho_{m,\ell})\), write
\(\rho_\ell=\rho_{\ell+1,\ell}\) and let \(\pi_\ell\) be evaluation at
\(\ell\). A family \(V_\ell:X_\ell\to X_{\ell+h}\) is
\emph{compatible of gain \(h\)} if
\[
 \rho_{m+h,\ell+h}V_m=V_\ell\rho_{m,\ell}
 \qquad(m\geq\ell).
\]
The gain \(h\) measures the shift in level independently of the cochain
degree.

\begin{lemma}[Closed-lift correction]\label{lem:closed-lift}
Let \(\rho:X'\to X\) be a chain map and \(G:X\to X'\) a map of
degree zero. Suppose \(s:X\to X\) and \(s':X'\to X'\) have degree
\(-1\) and satisfy
\[
 \rho G=1-\partial s,\qquad G\rho=1-\partial s',
 \qquad \rho s'=s\rho.
\]
For \(C=\partial G\), we have \(\rho C=0\), \(C\rho=0\) and
\(\partial C=0\). The map
\begin{equation}\label{eq:closed-correction}
 K=G-s'C
\end{equation}
is closed with \(\rho K=\rho G\) and \(K\rho=G\rho\).
If these data are compatible families, so is \(K\).
\end{lemma}

\begin{proof}
Applying \(\partial\) to the two composite identities gives
\(\rho C=0\) and \(C\rho=0\). Also \(\partial C=\partial^2G=0\), so
\[
 \partial(s'C)=(1-G\rho)C=C,\qquad \partial K=0.
\]
The correction vanishes after composition on either side since
\(C\rho=0\) and \(\rho s'C=s\rho C=0\).
All formulas preserve compatibility.
\end{proof}

\begin{proposition}[Smoothing an inverse system]\label{prop:tower}
Let \((X_\ell,D_\ell)\), \(\ell\geq J\), be cochain complexes whose
total spaces are Banach with closed homogeneous subspaces. Use the
total norms for all operator bounds. Assume that the differentials
are bounded and the chain transitions are contractions.
Let \(s_\ell\) and \(K_\ell\)
be compatible families of bounded maps of degrees \(-1\) and \(0\)
and gains \(0\) and \(1\), respectively. Suppose \(K_\ell\) is closed
and
\begin{equation}\label{eq:adjacent-homotopies}
 \rho_\ell K_\ell=1-\partial s_\ell,\qquad
 K_\ell\rho_\ell=1-\partial s_{\ell+1}.
\end{equation}
For each \(\epsilon>0\), suppose there is a compatible family of
bounded maps \(\st_\ell^\epsilon\) of degree zero and gain one with
\begin{equation}\label{eq:tower-smoothing}
 \norm{\rho_{\ell+1,\ell-1}\st_\ell^\epsilon
                 -\rho_{\ell,\ell-1}}\longrightarrow0
 \quad(\epsilon\longrightarrow0,\ \ell>J).
\end{equation}
Then for every \(j\geq J\), evaluation
\(\pi_j:X_\infty=\liminv X_\ell\to X_j\) is a continuous chain
homotopy equivalence. No density assumption is needed.
\end{proposition}

\begin{proof}
For each fixed \(\epsilon\), put
\begin{equation}\label{eq:regularized-step}
 z_\ell^\epsilon=s_\ell(1-\rho_\ell\st_\ell^\epsilon),
 \qquad
 L_\ell^\epsilon=K_\ell+
                    \partial(s_{\ell+1}\st_\ell^\epsilon).
\end{equation}
Both families are compatible. The map \(L_\ell^\epsilon\) is closed and
\begin{equation}\label{eq:step-identity}
 \rho_\ell L_\ell^\epsilon=1-\partial z_\ell^\epsilon.
\end{equation}
For \(\ell>J\), compatibility of \(s\) gives
\begin{equation}\label{eq:lost-level-small}
 \norm{\rho_{\ell,\ell-1}z_\ell^\epsilon}
 \leq \norm{s_{\ell-1}}\,
 \norm{\rho_{\ell,\ell-1}
                 -\rho_{\ell+1,\ell-1}\st_\ell^\epsilon}
 \longrightarrow0.
\end{equation}
Thus the error becomes small after a loss of one level.

Fix \(j\geq J\). Choose any \(\epsilon_0>0\) and set
\begin{equation}\label{eq:finite-products}
 F_0=1_{X_j},\qquad
 F_{n+1}=L_{j+n}^{\epsilon_n}F_n:X_j\longrightarrow X_{j+n+1}.
\end{equation}
For \(n\geq1\), once \(F_n\) is fixed, choose \(\epsilon_n\) so that
\begin{equation}\label{eq:summable-choice}
 \norm{\rho_{j+n,j+n-1}z_{j+n}^{\epsilon_n}F_n}\leq2^{-n}.
\end{equation}
Equation~\eqref{eq:lost-level-small} permits this choice for all input
vectors at once. Each \(F_n\) is bounded, and no uniform bound in
\(n\) is needed.

For fixed \(r\geq J\) and \(j+n\geq r\), write
\[
 F_{n,r}=\rho_{j+n,r}F_n,\qquad
 h_{n,r}=\rho_{j+n,r}z_{j+n}^{\epsilon_n}F_n.
\]
Closedness of \(F_n\) and \eqref{eq:step-identity} imply
\begin{equation}\label{eq:telescoping}
 F_{n+1,r}-F_{n,r}
              =-D_rh_{n,r}-h_{n,r}D_j.
\end{equation}
For \(m_r=\max(1,r-j+1)\), contractivity and
\eqref{eq:summable-choice} give
\(\norm{h_{n,r}}\leq2^{-n}\) whenever \(n\geq m_r\).
Hence \(F_{n,r}\) converges in operator norm to a closed map
\(F^{(r)}:X_j\to X_r\) satisfying
\begin{equation}\label{eq:limit-bound}
 \norm{F^{(r)}}\leq\norm{F_{m_r,r}}
                 +(\norm{D_r}+\norm{D_j})\,2^{1-m_r}.
\end{equation}
The limits \(F^{(r)}\) are compatible and define a continuous chain
map \(F:X_j\to X_\infty\). At level \(j\), the series
\[
 H_j=\sum_{n\geq0}h_{n,j}
\]
converges in operator norm by the tail bound. Telescoping gives
\begin{equation}\label{eq:first-homotopy}
 1-\pi_jF=D_jH_j+H_jD_j.
\end{equation}

For the homotopy on the inverse limit, define continuous operators by
their coordinates
\[
 \pi_r L_\infty^\epsilon
       =\rho_r L_r^\epsilon\pi_r,\qquad
 \pi_r z_\infty^\epsilon=z_r^\epsilon\pi_r.
\]
Compatibility and \eqref{eq:step-identity} give
\begin{equation}\label{eq:gain-identity}
 \pi_{r+1}L_\infty^\epsilon=L_r^\epsilon\pi_r,
 \qquad 1-L_\infty^\epsilon=\partial z_\infty^\epsilon.
\end{equation}
Using the \emph{same} sequence of parameters as above, define
\[
 \widehat F_0=1_{X_\infty},\qquad
 \widehat F_{n+1}=L_\infty^{\epsilon_n}\widehat F_n.
\]
Induction using the first identity in \eqref{eq:gain-identity} yields
\begin{equation}\label{eq:naturality-products}
 \pi_{j+n}\widehat F_n=F_n\pi_j,\qquad
 \pi_r(z_\infty^{\epsilon_n}\widehat F_n)
                  =h_{n,r}\pi_j\quad(r\leq j+n).
\end{equation}
In particular \(\widehat F_n\) tends coordinatewise to \(F\pi_j\).

Consider
\begin{equation}\label{eq:second-homotopy-series}
 H_\infty=\sum_{n\geq0}z_\infty^{\epsilon_n}\widehat F_n.
\end{equation}
At coordinate \(r\), the terms with \(n<m_r\) act by bounded operators
on \(\pi_r x\). By \eqref{eq:naturality-products}, each term with
\(n\geq m_r\) has norm at most \(2^{-n}\norm{\pi_jx}\). Hence for some
finite \(C_r\),
\begin{equation}\label{eq:second-continuity}
 \norm{\pi_rH_\infty x}
       \leq C_r\norm{\pi_rx}+2^{1-m_r}\norm{\pi_jx}.
\end{equation}
The coordinate sums are compatible and define a continuous linear map
on \(X_\infty\). Finally,
\[
 \partial(z_\infty^{\epsilon_n}\widehat F_n)
                 =\widehat F_n-\widehat F_{n+1}.
\]
Passing to coordinate limits with the bounded differentials gives
\begin{equation}\label{eq:second-homotopy}
 1-F\pi_j=DH_\infty+H_\infty D.
\end{equation}
This and \eqref{eq:first-homotopy} give the two homotopies. Since
\(\epsilon_0\) was arbitrary, the argument includes \(j=J\).
\end{proof}

\section{Regularization on the Hom complexes}
\label{sec:parametrix}

We verify Proposition~\ref{prop:tower} for the spaces
\eqref{eq:actual-blocks}. For any bounded coefficient map \(V\) and
Banach space \(C\),
\begin{equation}\label{eq:projective-bound}
 \norm{V\ct1_C}\leq\norm{V}.
\end{equation}
Apply \(V\) termwise to an algebraic tensor representation, take
the infimum in the projective norm, and extend by continuity.
Postcomposition gives the same bound on each operator block.

\subsection{The form-degree decomposition}

On smooth generator maps write
\begin{equation}\label{eq:hom-decomposition}
 D=\sd+\sum_{k=0}^N\mathcal E_k,\qquad
 \sd u=(d_A\ct1)u,\qquad
 \mathcal E_ku=\widehat{\E_Q^k}u-(-1)^{|u|}\widehat u\,\E_P^k.
\end{equation}
The graded extensions include the Koszul signs. Each \(\mathcal E_k\)
has cochain degree one and raises form degree by \(k\).
At level \(\ell\), write \(\mathcal E_{k,\ell}:X_\ell\to X_{\ell+k}\)
for the lift of the \(k\)-th term constructed below. Its contribution
to the fixed-level differential \(D_\ell\) is
\(\rho_{\ell+k,\ell}\mathcal E_{k,\ell}\).

For the target term, take a block
\[
 u:B^a\longrightarrow A^q_r\ct C^h,\qquad r=\ell-q.
\]
Project the generator components to index \(r\). When \(q+k\leq N\),
the target term has bound
\begin{equation}\label{eq:target-bound}
 m_{r,q,k}\,
 \norm{\E_Q^k:C^h\to A^k_r\ct C^{h+1-k}}\,\norm{u}.
\end{equation}
For the source term on \(B^a\), use the component of \(u\) defined
on \(B^{a+1-k}\). Writing \(h\) for its target fiber degree, we get
the bound
\begin{equation}\label{eq:source-bound}
 m_{r,k,q}\,\norm{u:B^{a+1-k}\to A^q_r\ct C^h}\,
 \norm{\E_P^k:B^a\to A^k_r\ct B^{a+1-k}}.
\end{equation}
In each case we apply a bounded map in one tensor factor and multiply
coefficients. The output coefficient lies in \(A^{q+k}_r\), at level
\(\ell+k\) since \((\ell+k)-(q+k)=r\). Terms with \(q+k>N\) vanish.
Summing over the finitely many blocks gives a bounded operator
\(\mathcal E_{k,\ell}:X_\ell\to X_{\ell+k}\). The bounds can depend on
the modules and on \(\ell\), while \(b\) is fixed.

Postcomposition with coefficient operators gives \(\sd,\sS,\sT^{\pm1}\)
of gain zero, and \(\sK^A,\st^\epsilon\) of gain one, with cochain
degrees \(1,-1,0,0,0\), respectively.
For example, \(S_A\) maps \(A^q_{\ell-q}\) to
\(A^{q-1}_{\ell-q+1}\) at the same shifted level. Compatibility follows
from that of the coefficient extensions and, for \(\mathcal E_k\),
by projecting the multiplication and insertion formulas.

The parametrix identity extends to the Banach coefficients and their
projective tensors. Postcomposition then gives on all of \(X_\ell\)
\begin{equation}\label{eq:whole-space-parametrix}
 \sd_\ell\sS_\ell+\sS_\ell\sd_\ell
             =\sT_\ell-\rho_\ell\sK^A_\ell.
\end{equation}
The module curvature identity gives \(D_\ell^2=0\) on every block.

\subsection{Normalization with noninjective transitions}

Define a map of degree and gain zero by
\begin{equation}\label{eq:leading-U}
 U_\ell=\sT_\ell+\mathcal E_{0,\ell}\sS_\ell
                              +\sS_\ell\mathcal E_{0,\ell}.
\end{equation}
The correction \(\sT_\ell^{-1}(U_\ell-\sT_\ell)\) strictly lowers
form degree. Its \((N+1)\)-st power vanishes, and therefore
\begin{equation}\label{eq:polynomial-inverse}
 U_\ell^{-1}=
 \sum_{m=0}^N
 \bigl[-\sT_\ell^{-1}(U_\ell-\sT_\ell)\bigr]^m\sT_\ell^{-1}.
\end{equation}
This inverse exists for arbitrarily large connection coefficients.

Put
\begin{equation}\label{eq:W-lift}
 W_\ell=\sK^A_\ell-
 \sum_{k=1}^N\rho_{\ell+k,\ell+1}
       \bigl(\mathcal E_{k,\ell}\sS_\ell
                         +\sS_{\ell+k}\mathcal E_{k,\ell}\bigr).
\end{equation}
The \(W_\ell\) are compatible bounded maps of degree zero and gain one.
Expanding \eqref{eq:hom-decomposition} gives
\begin{equation}\label{eq:unnormalized}
 \partial\sS_\ell=U_\ell-\rho_\ell W_\ell.
\end{equation}
Applying \(\partial\) yields \(\partial U_\ell=\rho_\ell\partial W_\ell\).
Set
\begin{equation}\label{eq:s-and-G}
 s_\ell=U_\ell^{-1}\sS_\ell,\qquad
 G_\ell=U_{\ell+1}^{-1}
                      \bigl(W_\ell+(\partial W_\ell)s_\ell\bigr).
\end{equation}
By the product rule, \(\partial U^{-1}=-U^{-1}(\partial U)U^{-1}\).
Substituting \eqref{eq:unnormalized} and using compatibility of
\(U^{-1}\) gives
\begin{equation}\label{eq:G-first}
 1-\partial s_\ell
 =U_\ell^{-1}\rho_\ell\bigl(W_\ell+(\partial W_\ell)s_\ell\bigr)
 =\rho_\ell G_\ell.
\end{equation}
Compatibility of \(G\) and \eqref{eq:G-first} at level \(\ell+1\) give
\begin{equation}\label{eq:G-second}
 G_\ell\rho_\ell=\rho_{\ell+1}G_{\ell+1}
                         =1-\partial s_{\ell+1}.
\end{equation}
This argument avoids cancelling \(\rho_\ell\).
Applying Lemma~\ref{lem:closed-lift} with \(C_\ell=\partial G_\ell\)
shows that the maps
\begin{equation}\label{eq:corrected-K}
 K_\ell=G_\ell-s_{\ell+1}C_\ell
\end{equation}
are closed, compatible, and satisfy \eqref{eq:adjacent-homotopies}.

\subsection{Smoothing and the free case}

The coefficient smoothing maps act by postcomposition on
\eqref{eq:actual-blocks}. For \(\ell\geq J+1\), let
\[
 \delta_\ell(\epsilon)=
 \max_{0\leq q\leq N}
 \norm{p^q_{\ell-q+1,\ell-q-1}t^{q,\epsilon}_{\ell-q}
                       -p^q_{\ell-q,\ell-q-1}},
\]
with the zero operator assigned norm zero. This finite maximum tends to zero
by \eqref{eq:smoothing}. Equation~\eqref{eq:projective-bound} gives
\begin{equation}\label{eq:whole-smoothing-bound}
 \norm{\rho_{\ell+1,\ell-1}\st_\ell^\epsilon
                        -\rho_{\ell,\ell-1}}
             _{\calL(X_\ell,X_{\ell-1})}
       \leq\delta_\ell(\epsilon).
\end{equation}
The bound holds on all of \(X_\ell\). Proposition~\ref{prop:tower}
and \eqref{eq:smooth-limit} prove Theorem~\ref{thm:main} for
bounded Banach-fiber modules, with
\eqref{eq:second-continuity} controlling the homotopy on smooth Hom.

\section{Cohesive summands and a strict curved enlargement}
\label{sec:projective}

The defining graded splitting of a cohesive module need not commute
with its differential. We construct a larger curved module for which
both splitting maps are closed.

\begin{lemma}\label{lem:curved-double}
Every cohesive curved left \(A\)-module \(R\) is a strict closed
direct summand of a curved module \(\widetilde R\) whose underlying
graded module is finite free. The construction uses smooth finite
matrices and extends compatibly to all \(A_j\), \(j\geq J\).
\end{lemma}

\begin{proof}
Choose the defining continuous graded presentation
\[
 R^\gr=eF,\qquad F=A^\gr\otimes W,\qquad e^2=e,
\]
with \(W\) finite-dimensional and graded, and put \(L=(1-e)F\).
On this complement define
\[
 \nabla_L=(1-e)(d_A\otimes1)|_L,\qquad
 \Theta=c\,\cdot-\nabla_L^2.
\]
The projected connection \(\nabla_L\) satisfies the left Leibniz rule.
For homogeneous \(a\),
\(\nabla_L^2(ax)=(ca-ac)x+a\nabla_L^2x\).
Hence \(\Theta\) is graded \(A\)-linear of degree two even for
noncentral \(c\). The Bianchi identity gives
\begin{equation}\label{eq:theta-commutator}
 \nabla_L\Theta=\Theta\nabla_L.
\end{equation}
Indeed, \([\nabla_L,c\cdot]=(d_Ac)\cdot=0\) and
\([\nabla_L,\nabla_L^2]=0\).

Use the signed shift \(L[-1]^n=L^{n-1}\).
On \(G(L)=L\oplus L[-1]\), define
\begin{equation}\label{eq:curved-double}
 \begin{split}
 a(x,y)&=(ax,(-1)^{|a|}ay),\\
 d_G(x,y)&=(\nabla_Lx+\Theta y,\ x-\nabla_Ly),\\
 h_G(x,y)&=(y,0).
 \end{split}
\end{equation}
Substitution verifies the left Leibniz rule, and
\eqref{eq:theta-commutator} gives
\[
 d_G^2(x,y)=(cx,cy),\qquad d_Gh_G+h_Gd_G=1.
\]
The graded \(A\)-linear map \(h_G\) of degree \(-1\) therefore contracts
\(G(L)\).

Take
\[
 \widetilde R=R\oplus R[-1]\oplus G(L),
\]
where \(R[-1]\) has the signed action and differential \(-d_R\).
The inclusion of \(R\) and its coordinate projection are closed,
and the projection retracts the inclusion. As graded modules,
\[
 \widetilde R^\gr\cong
 (R^\gr\oplus L)\oplus(R^\gr\oplus L)[-1]
       \cong F\oplus F[-1].
\]
This is free on \(W\oplus W[-1]\). With \(s\) denoting the
degree-one shift, the identification \(A^\gr\otimes W[-1]\to F[-1]\)
is
\[
 a\otimes s w\longmapsto(-1)^{|a|}s(a\otimes w).
\]
After transport, the differential differs from the free connection
by a graded-linear map determined by finitely many smooth generator
images.

Each entry of the presentation or its derivative is a fixed
coefficient in \(A\). Multiplication by an entry of degree \(q\) on
inputs of degree \(p\) uses only index \(j-p-q\geq b\) for nonzero
products. Thus all these matrices extend at every \(j\geq J\).
Tensoring preserves the split identities of the given graded
inclusion and retraction, so
\[
 A_j\widehat\otimes_A R\cong e_j(A_j^\gr\otimes W).
\]
The maps in \eqref{eq:free-base-change} respect the idempotent.
Thus the closed inclusion and projection also extend at every
\(j\geq J\), using only split scalar extension.
\end{proof}

\begin{remark}
We need only the strict retraction onto \(R\).
For \(A=R=\C\) in degree zero, the nonzero summand \(R[-1]\)
has zero differential and admits no contraction.
\end{remark}

For modules \(U,V\), choose closed inclusions \(i_U,i_V\) and
retractions \(p_U,p_V\) as above, using identities for graded-free
modules. The Hom complex is a dg retract of the graded-free one via
\[
 I(u)=i_Vu p_U,\qquad B(v)=p_Vv i_U,\qquad BI=1.
\]
These maps are continuous, bounded at each level and compatible with
completion. Under \eqref{eq:smooth-limit}, a compatible tuple in the
levelwise images of \(I\) corresponds to an element fixed by \(IB\),
since the projections jointly separate points. This identifies the
projective Hom spaces with their inverse limits.

Given the free comparison data \(F,H_j,H_\infty\), take
\begin{equation}\label{eq:compressed-data}
 B_\infty F I_j,\qquad
 B_jH_jI_j,\qquad B_\infty H_\infty I_\infty.
\end{equation}
Write \(\pi\) and \(\widetilde\pi\) for comparison on the smaller
and larger complexes, respectively. Naturality gives
\[
 \begin{aligned}
  1-\pi B_\infty F I_j &= B_j(1-\widetilde\pi F)I_j,\\
  1-B_\infty F I_j\pi &= B_\infty(1-F\widetilde\pi)I_\infty .
 \end{aligned}
\]
Now \eqref{eq:first-homotopy} and \eqref{eq:second-homotopy} give
the desired homotopies because \(I\) and \(B\) are chain maps.
This proves Theorem~\ref{thm:main}.

\section{Descent at a fixed level}
\label{sec:descent}

\begin{proof}[Proof of Corollary~\ref{cor:descent}]
For each \(U,V\in\{P,R\}\), write the comparison data of
Theorem~\ref{thm:main} as
\[
 \pi_{UV},\quad F_{UV},\quad H^j_{UV},\quad H^\infty_{UV}.
\]
Let the given equivalence at level \(j\) consist of closed degree-zero
maps \(f_j:P_j\to R_j\), \(g_j:R_j\to P_j\) and homotopies
\[
 g_jf_j-1=D h_j^P,\qquad f_jg_j-1=D h_j^R.
\]
Set
\[
 \begin{gathered}
 f=F_{PR}f_j,\qquad g=F_{RP}g_j,\\
 a=H^j_{PR}f_j,\qquad b'=H^j_{RP}g_j,\qquad
 \bar f=\pi_{PR}f,\quad \bar g=\pi_{RP}g.
 \end{gathered}
\]
The maps \(f,g\) are closed. The completed Hom homotopies give
\[
 f_j-\bar f=Da,\qquad g_j-\bar g=Db'.
\]
The graded Leibniz rule for composition gives
\begin{equation}\label{eq:completed-primitives}
 \begin{aligned}
 t_j^P&=h_j^P-b'\bar f-g_j a,
 &Dt_j^P&=\bar g\bar f-1,\\
 t_j^R&=h_j^R-a\bar g-f_j b',
 &Dt_j^R&=\bar f\bar g-1.
 \end{aligned}
\end{equation}
Put \(z_P=gf-1\), \(z_R=fg-1\), and define
\begin{equation}\label{eq:smooth-primitives}
 h_P=H^\infty_{PP}z_P+F_{PP}t_j^P,\qquad
 h_R=H^\infty_{RR}z_R+F_{RR}t_j^R.
\end{equation}
The elements \(z_P,z_R\) are closed, with
\(\pi_{PP}z_P=Dt_j^P\) and \(\pi_{RR}z_R=Dt_j^R\) by
\eqref{eq:completed-primitives}. The homotopy on smooth Hom yields
\[
 Dh_P=z_P,\qquad Dh_R=z_R.
\]
Equivalently,
\begin{equation}\label{eq:module-homotopies}
 gf-1_P=d_Ph_P+h_Pd_P,\qquad
 fg-1_R=d_Rh_R+h_Rd_R.
\end{equation}
The maps \(f,g,h_P,h_R\) belong to the smooth Hom complexes, so they
are continuous and graded \(A\)-linear. The argument requires no compatibility
of the \(F_{UV}\) with composition.
\end{proof}

\section{Two obstructions in the comparison argument}
\label{sec:obstruction}

\begin{example}[Failure of norm density]\label{ex:circle}
Fix an integer \(j\geq2\) and let \(B=H^j(S^1)\).
Every continuous linear \(u:B\to C^\infty(S^1)\) factors, as a map into
\(H^j(S^1)\), through \(H^{j+1}(S^1)\). The inclusion into \(H^j(S^1)\)
is compact. Its Fourier cutoffs have finite rank and the tail norm is
bounded by
\[
 \sup_{|n|>m}(1+n^2)^{-1/2}\longrightarrow0.
\]
Thus every operator in the image of
\[
 \calL(B,C^\infty(S^1))\longrightarrow\calL(B,H^j(S^1))
\]
is compact. The normalized Fourier modes \(v_n\) converge weakly to zero,
so \(\norm{Tv_n}\to0\) for each compact \(T\). Hence \(\norm{1-T}\geq1\),
which excludes the identity from the norm closure of the image.
\end{example}

To see this block in Theorem~\ref{thm:main}, take \(A=\Omega^*(S^1)\)
with the \(H^r\) norms in both degrees. Here \(b=N=1\) works.
For \(r\geq1\), the product bound follows from Leibniz's rule and
\(H^1(S^1)\subset L^\infty(S^1)\), the latter by Cauchy--Schwarz on
Fourier coefficients. Take \(T_A=1\) and let \(K_A\) project onto the
constant modes in both degrees. On one-forms, \(S_A\) divides the
\(n\)-th coefficient by \(in\) for \(n\ne0\) and kills the constant
mode. Set \(S_A=0\) on functions. This gives
\(d_AS_A+S_Ad_A=1-K_A\) with the required gain of one derivative.
Fourier cutoffs give \eqref{eq:smoothing} by the same tail estimate.

Put \(B\) in degree zero, take \(P^\gr=A^\gr\ct B\) with
\(d_P=d_A\ct1\), and set \(Q=A\). The displayed map is the degree-zero
comparison. The degree-zero transition from \(j+1\) to \(j\) also
has nondense range, since its image consists of compact operators.
The Hom differential sends the identity block to differentiation,
so the obstruction concerns norm density before passing to cohomology.

\begin{example}[A nonclosed lift]
Let \(X=(\C\xrightarrow{1}\C)\) in degrees \(-1,0\) and
\(Y=(\C\xrightarrow{1}\C)\) in degrees \(0,1\), with their standard
contractions \(s_X,s_Y\). Take \(\rho:Y\to X\) to be zero, and let
\(G:X\to Y\) be the identity between the degree-zero terms and zero
elsewhere. Then
\[
 \rho G=1-\partial s_X=0,\qquad
 G\rho=1-\partial s_Y=0,
\]
but \(\partial G\ne0\). In this algebraic example the correction
\(G-s_Y\partial G\) of Lemma~\ref{lem:closed-lift} vanishes.
\end{example}

\section{A finite-jet obstruction to smoothing}
\label{sec:smoothing-obstruction}

In \cite[Definition~2.1.2, p.~10]{AB}, all smoothing operators share a
base \(b\), and convergence is requested for \(r\geq b\) wherever
the indicated levels are defined.
Assumption~\ref{ass:coefficients} asks for convergence only at
\(r\geq b+1\). Even this requirement can fail for finite-rank
transitions.

\begin{proposition}\label{prop:jets-no-smoothing}
Let \(F=\C[[z]]\) with the increasing seminorms
\[
 \norm{\sum_{k\geq0}a_kz^k}_r=\sum_{k=0}^r|a_k|.
\]
Every transition \(F_{r+1}\to F_r\) is finite rank, hence approximable.
For every common base \(b\), every compatible family of bounded maps
\(t^\epsilon_r:F_r\to F_{r+1}\), \(r\geq b\), fails
\eqref{eq:smoothing} at \(r=b+2\).
\end{proposition}

\begin{proof}
The completion \(F_r\) consists of polynomials of degree at most
\(r\) with the coefficient \(\ell^1\) norm. Transitions truncate
coefficients. Take the unit vector \(v=z^{b+1}\) in \(F_{b+2}\).
Compatibility gives
\[
 p_{b+3,b+1}t^\epsilon_{b+2}v
     =t^\epsilon_b p_{b+2,b}v=0,
 \qquad p_{b+2,b+1}v=z^{b+1}.
\]
Thus for every \(\epsilon>0\) we have
\begin{equation}\label{eq:jet-error-lower-bound}
 \norm{p_{b+3,b+1}t^\epsilon_{b+2}
                    -p_{b+2,b+1}}_{\calL(F_{b+2},F_{b+1})}
           \geq1.
\end{equation}
This includes \(b=0\). For operators induced by a single map
\(t^\epsilon:F\to F\) at each parameter, the same vanishing follows
from its bound at the common base, even with a parameter-dependent
constant,
\[
 \norm{t^\epsilon z^{b+1}}_{b+1}
       \leq C_{b,\epsilon}\norm{z^{b+1}}_b=0. \qedhere
\]
\end{proof}

\begin{corollary}\label{cor:formal-derham-hypothesis}
The one-variable formal de Rham algebra
\[
 A^0=\C[[z]],\qquad A^1=\C[[z]]\,dz,\qquad
 d_Af=f'(z)\,dz,
\]
with the same seminorms in both degrees, has finite-rank transitions
and satisfies all parts of Assumption~\ref{ass:coefficients} except
smoothing.
\end{corollary}

\begin{proof}
Give \(A\) zero curvature and its usual wedge product, and put
\[
 S_A\Bigl(\sum_{k\geq0}a_kz^k\,dz\Bigr)
       =\sum_{k\geq0}\frac{a_k}{k+1}z^{k+1},\qquad S_A|_{A^0}=0.
\]
Let \(T_A=1\), let \(K_Af=f(0)\) on \(A^0\), and let \(K_A=0\)
on \(A^1\). Formal differentiation and integration give
\(d_AS_A+S_Ad_A=1-K_A\) in both degrees.
For \(r\geq1\),
\[
 \norm{d_A f}_{r-1}\leq r\norm{f}_r,
\]
and for \(r\geq0\),
\[
 \norm{S_A\omega}_{r+1}\leq\norm{\omega}_r,\qquad
 \norm{K_Af}_{r+1}\leq\norm{f}_r.
\]
Coefficient convolution gives \(\norm{fg}_r\leq\norm{f}_r\norm{g}_r\),
also for products with a one-form. All transitions have finite rank.
Proposition~\ref{prop:jets-no-smoothing} rules out smoothing in
degree zero.
\end{proof}

\begin{remark}\label{rem:smoothing-scope}
For the finite-jet seminorms of \cite[Example~2.1.12, pp.~11--12]{AB},
the one-variable formal de Rham algebra thus fails the smoothing
condition in \cite[Definition~2.1.2]{AB}. The implication from
approximability claimed in \cite[Remark~2.1.3]{AB} requires a further
hypothesis or a change of formulation. The obstruction concerns only
the stated grading and smoothing definition. It gives no counterexample
to either main theorem of \cite{AB}.
\end{remark}

\section{Application to the perfectness criterion}
\label{sec:application}

Let \(M^\gr=A^\gr\ct V\) be as in \cite[Proposition~2.5.2]{AB}.
Fix one admissible fiber level \(i\) and set
\[
 B^a=V^a_{i-a},\qquad P^\gr=A^\gr\ct B.
\]
Here admissibility means that the localizations exist and the
generator maps extend with smooth coefficients. Each \(V^a\) has
dense image in \(B^a\), so elementary tensors from \(M\) have dense
span in \(P\). The extended connection therefore has square \(c\)
by continuity. We use the finite-support interpretation of the
Fr\'echet--Fredholm complex hypothesis, since a large pre-complex in
\cite[Definition~2.1.2]{AB} has finitely many cochain spaces.

Retain the hypotheses of \cite[Proposition~2.5.2]{AB}, including
the fiber parametrix and approximability used in its earlier steps.
Assume the coefficient data of Assumption~\ref{ass:coefficients}.
With \(i\) fixed, choose \(j\geq b+N\) before choosing a cohesive
model. Given a cohesive \(A\)-module \(R\) and closed maps and
homotopies exhibiting \(P_j\simeq R_j\), apply
Theorem~\ref{thm:main} to the four pairs from \(\{P,R\}\).
Corollary~\ref{cor:descent} gives \(P\simeq R\) at this fixed choice
of \(i,j\). An equivalence known only at \(j<J\) would require
additional information.

The construction of \(R\), the equivalence \(P_j\simeq R_j\), and
the preceding equivalence \(M\simeq P\) with the fiber semi-completion
are separate steps. Our result addresses the last descent step only.
The gauge-regularity and tensor-grading questions in the broader
argument of \cite{AB} lie outside its scope.

For the semi-completion step, \cite[p.~19]{AB} cites
Proposition~1.2.14 of Antweiler. In the edition used here, the
related reflection result is \cite[Proposition~1.3.15, p.~12]{Ant}
for nonnegative dg-algebras. The curved right modules of
\cite[Definition~1.8.1]{Ant} satisfy \(d_M^2(x)=-xc\) in our notation.
Our proof for curved left modules is independent of that reflection
result. Lemma~\ref{lem:tensor-limit} gives the tensor reconstruction
directly with the conventions of \cite[Definitions~A.1 and~A.5]{Ant}.

\subsection*{Boundary cases}
Zero modules and zero fiber blocks are allowed. For \(N=0\), the
inverse in \eqref{eq:polynomial-inverse} reduces to
\(\sT_\ell^{-1}\). The proof of Proposition~\ref{prop:tower} includes
\(j=J\). Fiber degrees can have either sign since coefficient indices
depend only on form degree. The argument uses finite support in both
gradings. It requires no nuclearity, and the connection coefficients
may be arbitrarily large.

\medskip
\noindent\textbf{Use of AI.}
AI tools contributed to the proofs, drafting and review.

\end{document}